\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{fancyhdr}

\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\usepackage{orcidlink}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.6ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\one}{\mathbf 1}
\newtheorem{problem}[theorem]{Problem}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\vp}{\varphi}

\newcommand{\R}{\mathcal R}
\newcommand{\Sg}{\mathfrak S(N)}
\newcommand{\Ip}{\mathcal I}
\newcommand{\Pl}{P^-}
\newcommand{\K}{\mathcal K}

\newcommand{\Z}{\mathbb Z}

\newcommand{\TT}{\mathbb T}
\newcommand{\av}[1]{\overline{#1}}
\newcommand{\cov}{\operatorname{Cov}_N}
\newcommand{\XX}{X_N}
\newcommand{\BB}{\mathcal B}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\M}{\mathcal M}
\newcommand{\sh}{\mathcal A}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\surv}{\mathrm{surv}}
\numberwithin{equation}{section}
\title{Inverse Residue Symmetry and Dense Poisson\\Frequencies in the Binary Goldbach Problem}
\hypersetup{pdftitle={Inverse Residue Symmetry and Dense Poisson Frequencies in the Binary Goldbach Problem},pdfauthor={Muhamad Wakid},pdfsubject={Analytic number theory},pdfkeywords={Binary Goldbach problem, Poisson summation, sieve methods, Kloosterman fractions}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{December 2026}
\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
For fixed even $N$ we study the Poisson terms for $ab+cd=N$ according to the inverse residue $k\bar c/a\bmod 1$. Pairing odd Ramanujan denominators with their doubles makes the centered sequences vanish on even integers. We obtain a power saving for the difference between the sums on any arc and its translate by $1/2$. Using the zero-free half-plane $\real s>7/8$ for Dirichlet $L$-functions and a zero-density estimate, we also obtain a power saving on arcs of length at most $N^{-h}$ for $4/15<h<1/3$, uniformly in the center. With Dirichlet GRH the latter estimate holds for every fixed $0<h<1/3$.

The half-circle sum recovers half of the normalized signed remainder in the companion paper. A second representation removes semiprimes from both arguments. If the number of ordered central prime pairs is $o(\mathfrak S(N)N/(\log N)^2)$ along a sequence, then for each sufficiently large target in it a single cell contributes positively on many disjoint pairs of translated arcs, with more than $N^{1/156}$ positive contributions from distinct modes on each arc. A character example shows that the norm and support bounds alone cannot give the required cancellation in the dense band. The total signed contribution remains undetermined.
\end{abstract}
{\small\noindent\textit{MSC2020.} Primary 11P32. Secondary 11N35, 11L07, 11M26, 11P55.\par
\noindent\textit{Keywords.} Binary Goldbach problem, inverse residues, Poisson summation, linear sieve, Kloosterman fractions.\par}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\section{Introduction}\label{intro}
Fix a sufficiently large even integer $N$. Given coprime positive integers $a,c$, the equation $ab+cd=N$ restricts $b$ to a progression of difference $c$. After Poisson summation the phase in the variable $x=ab$ is
\begin{equation}\label{phase}
 k\Phi_{a,c}(x)=k\left(N\frac{\bar a}{c}-\frac{x}{ac}\right),
 \qquad a\bar a\equiv1\pmod c .
\end{equation}
The inverse of the other short factor supplies a second coordinate,
\begin{equation}\label{coordinate}
 t_{a,c,k}=\frac{k\bar c}{a}\pmod1,\qquad c\bar c\equiv1\pmod a .
\end{equation}
As $k$ traverses a complete residue system modulo $a$, these points visit each multiple of $1/a$ once. Restricting $t_{a,c,k}$ to an interval generally selects a scattered set of integers $k$. This distinction matters in a band containing as many frequencies as there are possible short factors.

In \cite{PS} the frequency estimates are for sparse sets of integers $k$, consecutive ranges of $k$ and smooth cutoffs near fixed rational inverse residues. Here our question is how the signed mass is distributed over a continuum of possible endpoints in \eqref{coordinate}. The sharp interval estimate requires Fourier energy bounds uniform even at centers depending on $N$. This distinction allows information about a single signed sum to be transferred to many disjoint intervals. We keep $N$ fixed in the analytic estimates.

\subsection{Results}
Write $e(t)=\exp(2\pi i t)$, $\TT=\mathbb R/\mathbb Z$, $T=\log N$, $L=\log T$ and $\Ip=[N/L,N-N/L]$. Put
\begin{equation}\label{scale}
 \Sg=\prod_{p\mid N}\frac p{p-1}
       \prod_{p\nmid N}\left(1-\frac1{(p-1)^2}\right),
 \qquad \XX=\frac{\Sg N}{T^2}.
\end{equation}
The products run over primes. For even $N$, $\Sg\gg1$ and $\Sg=N^{o(1)}$.

A cell consists of four lists of prime intervals giving the four factors in $ab+cd=N$. The short scales satisfy $N^{1/3}/L\ll A\ll N^{1/2-\xi}$ and $N^{1/10}/L\ll C\ll N^{1/2-\xi}$. Section~\ref{notation} defines the centered sum $\R^{\surv}(I)$ with inverse residue in $I$, restricted to primitive modes above a small power of $N$. Using the zero-free half-plane $\real s>7/8$ of \cite{zero} and the density estimate of Chen, Gupta and Li \cite[Theorem 1.2]{cgl}, we prove for every fixed $4/15<h<1/3$, with some $\eta>0$,
\begin{align}
 \sup_{I\text{ arc}}\big|\R^{\surv}(I)-\R^{\surv}(I+1/2)\big|
       &\ll N^{1-\eta},\label{summaryone}\\
 \sup_{|I|\le N^{-h}}\big|\R^{\surv}(I)\big|&\ll N^{1-\eta}.\label{summarytwo}
\end{align}
We first prove cancellation of odd Fourier twists by shifting a divisibility condition. Smoothing the endpoints of an arc then costs a sum over short arcs. To control that cost, we approximate an arbitrary center by a rational of denominator $\le N^{h/2}$. For every sufficiently small fixed $\omega>0$ the product of the modulus and the required Mellin height is $O(N^{1-h/2+\omega})$. The inequality $1-h/2<13/15$ explains the lower limit on $h$ in this argument. A separate bilinear argument works also for smaller $h$ when $cd$ has a sufficiently small prime factor.

Proposition~\ref{prop:dirichlet-short} gives a second proof of \eqref{summarytwo} under the stronger input of the generalized Riemann hypothesis for Dirichlet $L$-functions (Dirichlet GRH). It allows every fixed $0<h<1/3$ without a small prime factor condition. The saving may depend on $h$. This extension is separate from the proofs of \eqref{summaryone} and \eqref{summarytwo} in Sections~\ref{parity}--\ref{compat}.

Write $R_c(N)$ for the number of ordered prime pairs of sum $N$ with both summands in $\Ip$. Let $\mathcal B_{\rm full}$ denote the normalized upper limit of the signed remainder in \cite{PS}. The corresponding upper limit $\LL_{\rm half}$ on $[-1/4,1/4)$ is defined in Section~\ref{fullapplication}. We prove
\begin{equation}\label{preview}
 2\LL_{\rm half}=\mathcal B_{\rm full},\qquad
 \LL_{\rm half}\le0.165\quad\Longrightarrow\quad
 R_c(N)\ge0.0014\XX .
\end{equation}
The conclusion holds for all sufficiently large even $N$. The premise in \eqref{preview} is equivalent to the full-circle bound $\mathcal B_{\rm full}\le0.33$. Translation symmetry controls the difference of the two halves and leaves their common main term undetermined. The separate test $\LL(3/10)\le0.163$ in Theorem~\ref{thm:final} uses a smaller collection of cells and includes the cost of the omitted means. Both upper bounds remain open.

Theorem~\ref{cor:spread} uses \eqref{summaryone} to locate positive contributions on \emph{both} members of many pairs of disjoint translated arcs. If $R_c(N)=o(\XX)$ along a sequence, then for each sufficiently large $N$ in it these contributions occur in a single cell $j=j(N)$, with more than $N^{1/156}$ positive contributions from distinct modes on each arc. The character example in Section~\ref{example} explains why estimates based solely on the norms and spectral supports of general coefficients cannot settle the dense band.

\subsection{Relation to the signed sieve}
The starting point is the signed switching identity of \cite[\S7]{PS}, based on Chen's method \cite{chenorig}. The earlier papers \cite{I,II} use central divisor sums and signed composite correlations. Here the paired model, odd twists, sharp projections and uniform estimate at arbitrary centers are the ingredients of the symmetry argument. We invoke the primitive and sparse frequency estimates of \cite{PS} only after establishing that symmetry for the full sum. Lemma~\ref{prime} uses the $7/8$ half-plane for all Dirichlet characters. In the first case of Proposition~\ref{localprop} we also apply the density estimate to the character mean square. The bilinear proof in the second case uses Lemma~\ref{prime} alone for prime cancellation.

Sections~\ref{weights}--\ref{end} give an alternative arithmetic representation using a cofactor correction on each side. It forces both short divisors above $N^{1/3}/L$ and both summands to have at least three prime factors. In this representation one can also omit pairs of triples having only large prime factors at an explicit cost. All references to \cite{PS} use the section and equation numbers of the companion manuscript dated December 2026.

\section{Prime products and the inverse residue}\label{notation}
Fix $\theta,\xi>0$ with $\theta\le 0.005$ and $\xi<1/12$. By a prime interval we mean the primes in a real interval contained in $[Y,2Y]$ with $Y\gg N^\theta$, all above $N^\theta$, with the primes dividing $N$ removed. For a list of such intervals take the Dirichlet convolution of their prime indicators. Its value counts choices yielding a given product. Denote the four resulting sequences by $\alpha,\beta,\gamma,\delta_1$, on $a,b,c,d$ respectively. Every list is nonempty. Within each of the two products $ab,cd$ the intervals are pairwise disjoint. The number of prime variables is bounded in terms of $\theta$.

Write $A,B,C,D$ for the products of the corresponding scales $Y$. Up to fixed constants each sequence is supported on its indicated scale. We assume
\begin{equation}\label{sizes}
 N/L\ll AB,CD\ll N,\qquad N^{1/3}/L\ll A\ll N^{1/2-\xi},\qquad N^{1/10}/L\ll C\ll N^{1/2-\xi}.
\end{equation}
The coefficients are bounded in terms of $\theta$. Let $W$ be real and smooth, supported on $[1/L,1-1/L]$, with bounded supremum and with $\|W^{(j)}\|_\infty\ll_j T^{O_j(1)}$ for every fixed $j$. The real density $g_B$ is obtained by pushing the product of the measures $\dd v/\log v$ on the underlying real intervals forward under multiplication. It is extended by zero. Its supremum and total variation are $O_\theta(1)$, by fixing all but one factor and integrating the resulting reciprocal measures. Use the same convention for $g_A,g_C,g_D$.

\subsection{A centering which preserves parity}
Let $\nu=\min(\xi,\theta)/100$, $Q=N^\nu$. Define a set of denominators and a Ramanujan polynomial by
\begin{align}
 \QQ&=\{q\in\mathbb N:q\le Q\}\ \cup\ \{2r:r\le Q,\ r\ \text{odd}\},\label{den}\\
 c_q(v)&=\sum_{j\bmod q}^{*} e(jv/q),\qquad
 \Pi(v)=\sum_{q\in\QQ}\frac{\mu(q)}{\vp(q)}c_q(v)
       =(1-(-1)^v)\sum_{\substack{r\le Q\\r\ {\rm odd}}}
                         \frac{\mu(r)c_r(v)}{\vp(r)}.\label{poly}
\end{align}
The star denotes reduced residues. The last equality follows from multiplicativity, since terms divisible by four have zero coefficient. Thus $\Pi$ vanishes on every even integer. The set of reduced fractions with denominators in $\QQ$ is invariant under translation by $1/2$. Indeed the translation pairs an odd denominator with its double and preserves a denominator divisible by four.

Write $\beta_*=\beta-g_B\Pi$ and $\delta_*=\delta_1-g_D\Pi$ on the integers. For a sequence $v$ use $\widehat v(t)=\sum_n v(n)e(-nt)$, with the $L^2$ interpretation where needed. For real functions use the same sign and Lebesgue measure. Put
\begin{align}
 \sh_B&=\bigcup_{q\in\QQ}\bigcup_{j\bmod q}^{*}
   \{t\in\TT:\|t-j/q\|\le Q/B\},\notag\\
 \widehat f(t)&=\one_{[-1/2,1/2]\setminus\sh_B}(t)\widehat{\beta_*}(t),
 \qquad f(y)=\int_{\mathbb R}\widehat f(t)e(ty)\dd t .\label{fdef}
\end{align}
Here $\|t\|$ is distance to the nearest integer. Define $g$ analogously at length $D$ using $\delta_*$. Periodic extension of each cut transform is anti-periodic under translation by $1/2$, since the original sequence is supported on odd integers. In particular
\begin{equation}\label{exactodd}
                         f(2m)=g(2m)=0\qquad(m\in\mathbb Z).
\end{equation}
The extended denominator set changes the decomposition used in \cite{PS}. Proposition~10.2 of \cite{PS} permits this larger set in both factors. We use that fact in Lemma~\ref{cellcenter}.

\subsection{The sums and the two interval theorems}
For a bounded multiplier $b_{a,c,k}$ independent of $x$ let
\begin{equation}\label{R}
 \K_b(k)=\sum_{(a,c)=1}\frac{\alpha(a)\gamma(c)}{ac}\, b_{a,c,k}
 \int_{\mathbb R}W(x/N) f(x/a)g((N-x)/c)e(k\Phi_{a,c}(x))\dd x .
\end{equation}
For a function $M$ on $\TT$ take $b_{a,c,k}=M(t_{a,c,k})$ and write $\R(M)=\sum_k\K_b(k)$. The notation $\R(I)$ means $M=\one_I$ for an arc $I$. We use half-open intervals, with any endpoint convention allowed in the estimates. The argument $1$ denotes the constant function. For fixed $0<\kappa<1/132$ define $\R^{\surv}$ by imposing in addition
\begin{equation}\label{cuts}
                     (k,ac)=1,\qquad |k|>N^\kappa.
\end{equation}
The inverse fractions at modulus one are taken as zero modulo one. After Fourier inversion in both factors the transform of $W$ occurs at $N(k-ct+av)/(ac)$, where $|t|,|v|\le1/2$. Smooth decay and \eqref{sizes} show that the total contribution of $|k|>2(a+c)$, with bounded multipliers, is $O_J(N^{-J})$ for every $J$. The two Fourier $L^1$ norms are polynomially bounded by \eqref{fdef}. All the sums after integration converge absolutely.

\begin{theorem}[Translation by one half]\label{thm:trans}
Use the Dirichlet zero-free half-plane $\real s>7/8$ of \cite{zero}. Under \eqref{sizes}, fix $0<h<1/3$. Assume either
\begin{equation}\label{conditions}
 h>4/15
 \quad\text{or}\quad
 \text{one prime interval of $cd$ has scale $P\le N^u$ for fixed $\theta\le u<h$.}
\end{equation}
Then \eqref{summaryone} holds for some $\eta>0$. In particular for $I_0=[-1/4,1/4)\bmod 1$,
\begin{equation}\label{half}
 \R^{\surv}(1)=2\R^{\surv}(I_0)+O(N^{1-\eta}).
\end{equation}
\end{theorem}
\begin{theorem}[Short intervals]\label{thm:short}
Under the same hypotheses \eqref{summarytwo} holds. In particular, if $4/15<h<1/3$, both conclusions hold without any further restriction on the individual prime intervals. Both theorems also hold with $\R$ in place of $\R^{\surv}$.
\end{theorem}
The savings are uniform for a fixed bound on the number of factors, the smoothness bounds on $W$ and fixed positive margins in the scale conditions. We allow $\eta$ to decrease between occurrences. The symbol $N^{o(1)}$ in upper bounds permits a factor $C_\epsilon N^\epsilon$ for every fixed $\epsilon>0$.

\section{Odd Fourier twists}\label{parity}
\subsection{Prime sums and the deleted arcs}
We use the Dirichlet nonvanishing theorem of \cite{zero}. For every Dirichlet character, including the principal one, there are no zeros of $L(s,\chi)$ in $\real s>7/8$. The pole at one in the principal case is treated separately. We record the dependence on the modulus and the height in the consequence we need.

\begin{lemma}\label{prime}
For $\chi$ modulo $q\le N$, $N^\theta\ll Y\le N$, an interval $J\subset[Y,2Y]$ and real $s$ with $|s|\le N^3$,
\begin{equation}\label{pnt}
 \sum_{\substack{p\in J\\p\nmid N}}\chi(p)p^{-is}
 =\one_{\chi\ {\rm principal}}\int_J \frac{v^{-is}}{\log v}\dd v
       +O(Y^{8/9}T^{O(1)}).
\end{equation}
In particular the sum with weight $p^{-1-is}$ is
$\ll T^{O(1)}((1+|s|)^{-1}+Y^{-1/9})$.
\end{lemma}
\begin{proof}
For the primitive inducing character apply truncated Perron inversion to
$-(L'/L)(w+is,\chi) X^w/w$ at a half-integer endpoint $X\asymp Y$, starting at $1+1/T$ with height $N^6$. The endpoint error is $O(1)$ by the bound $\Lambda(n)\le\log n$ and half-integer spacing. Move the line to $\real w=8/9$. The standard local partial fraction formula for the logarithmic derivative and the zero count in a unit ordinate interval \cite[\S\S12--16]{dav} give an $O(T^2)$ bound on the new line and horizontal segments. Indeed the horizontal distance to every nontrivial zero is at least $8/9-7/8$, the principal pole is separated from the contours, and $q(2+|\Im w+s|)$ is polynomial in $N$. Thus the only residue is $X^{1-is}/(1-is)$ in the principal case and the new contour costs $O(X^{8/9}T^3)$. Removing prime powers and primes dividing $qN$ costs $O(\sqrt X\,T^2+T^2)$. Partial summation with $1/\log v$ proves \eqref{pnt}, including a change of endpoints by $O(1)$. For the additional factor $1/p$, integrate the principal term by parts in $\log v$ when $|s|\ge1$.
\end{proof}

\begin{lemma}\label{l:core}
For $f$ in \eqref{fdef} and analogously for $g$,
\begin{align}
 \|f\|_\infty+\|f'\|_\infty&\ll N^{o(1)},&
 \|f\|_2^2&\ll BN^{o(1)},\notag\\
 \sum_{j\in\Z}|f(j)-\beta_*(j)|^2&\ll BN^{-\eta},&
 {\rm Var}(\widehat f)&\ll N^4 .\label{inputs}
\end{align}
\end{lemma}
\begin{proof}
The identity $c_q(v)=\sum_{s\mid(q,v)}s\mu(q/s)$ gives $|\Pi(v)|\ll N^{o(1)}$ for $1\le v\ll N$. In fact, for each $s\mid v$ one sums $s/\vp(q)$ over multiples of $s$ up to $2Q$, at a cost at most $N^{o(1)}$. The uncut interpolant and its first derivative are bounded by $N^{o(1)}$ since
$\int_{-1/2}^{1/2} t^j e(ty)\dd t\ll(1+|y|)^{-1}$ for $j=0,1$ and the sum of these majorants on the support costs $O(T)$. Plancherel gives the continuous squared norm. The variation bound follows from the derivative of the finite Fourier polynomial and the $O(Q^2)$ endpoints.

Let $t=l/q+z$, $(l,q)=1$, $q\in\QQ$, $|z|\le Q/B$. For the raw product, fix all prime factors but one. Those fixed factors are units modulo $q$. Expand the additive character of the remaining prime on the units modulo $q$. The principal coefficient is $\mu(q)/\vp(q)$, independently of the fixed factors, and the absolute sum of coefficients is at most $q$. By \eqref{pnt} at $s=0$ and partial summation, the extra phase at offset $z$ costs $O(1+Q)$ in variation. Replacing the other prime sums by integrals in turn gives
\begin{equation}\label{core}
 \widehat\beta(l/q+z)=\frac{\mu(q)}{\vp(q)}
 \int g_B(v)e(-zv)\dd v+O(BQ^2N^{-\theta/9+o(1)}).
\end{equation}
For the model, the matching fraction gives the same integral up to $O(1+Q)$ by bounded variation. Every other fraction has distance $\gg Q^{-2}$ from $t$, so geometric summation gives a total $O(Q^3)$ using $\sum_{q\in\QQ}|\mu(q)|\ll Q$. The union of deleted arcs has measure $O(Q^3/B)$. Consequently the deleted transform has $L^1$ norm
$\ll Q^5N^{-\theta/9+o(1)}+Q^6/B$ and squared $L^2$ norm
$\ll BQ^7N^{-2\theta/9+o(1)}+Q^9/B$. Both save a power relative to $1$ and $B$, respectively. Fourier inversion and Parseval on $\TT$ finish the proof.
\end{proof}

\subsection{The shifted progression}
\begin{proposition}\label{oddprop}
For each fixed $\tau>0$ and every odd integer $\ell$ with $|\ell|\le AN^{-\tau}$,
\begin{equation}\label{odd}
                    \R(e(\ell\,\cdot))\ll N^{1-\eta}.
\end{equation}
The estimate requires only \eqref{sizes} and the cell hypotheses preceding it.
\end{proposition}
\begin{proof}
By reciprocity,
\[
 k\Phi_{a,c}(x)+\ell k\bar c/a
 \equiv k\left((N-\ell)\bar a/c-(x-\ell)/(ac)\right)\pmod1 .
\]
At fixed coprime $a,c$, Poisson summation in $k$ samples the single progression
$a\mid n-\ell,\ c\mid N-n$. Its spacing $ac$ cancels the factor $1/(ac)$. The result is
\begin{equation}\label{sample}
 \sum_{(a,c)=1}\alpha(a)\gamma(c)
 \sum_{\substack{n\in\Ip\\a\mid n-\ell,\ c\mid N-n}}
 W(n/N) f(n/a)g((N-n)/c).
\end{equation}
Changing $f(n/a)$ to $f((n-\ell)/a)$ costs $O(N^{1-\tau+o(1)})$ by \eqref{inputs}, since the positive integers $n-\ell,N-n$ have $N^{o(1)}$ divisors. The resulting product is zero. Indeed $a,c$ are odd, while $(n-\ell)+(N-n)$ is odd, so one of the two integer arguments is even. Use \eqref{exactodd}.
\end{proof}

Taking $\ell=0$ in the sampling identity itself gives an equality we will use later. For two sequences $F,G$ define
\begin{equation}\label{cellform}
 \mathcal S(F,G)=\sum_{ab+cd=N}W(ab/N)\alpha(a)F(b)\gamma(c)G(d).
\end{equation}
Every contributing pair of short factors is coprime since $(ac,N)=1$. For $v$ supported at a long scale, or the difference of the two sequences in \eqref{inputs},
\[
 \sum_{1\le n\le N}\left|\sum_{a\mid n}\alpha(a)v(n/a)\right|^2
 \ll A N^{o(1)}\sum_j|v(j)|^2
\]
by Cauchy--Schwarz over divisors. Using this estimate on both sides gives
\begin{equation}\label{compare}
                 \R(1)=\mathcal S(\beta_*,\delta_*)+O(N^{1-\eta}).
\end{equation}
In particular, the shift argument proving \eqref{odd} involves no sum over targets $N-\ell$.

\section{Sharp intervals of inverse residues}\label{sharp}
For each $a$ let $J_a$ be an interval in $\mathbb Z/a\mathbb Z$. It may depend on $a$. Suppose every $j/a$, $j\in J_a$, belongs to a common arc $I\subset\TT$. Write $\R[J]$ for the sum of \eqref{R} over $k$ with multiplier $\one_{k\bar c\bmod a\in J_a}$. More generally allow weights $b_a(j)$ on these intervals of bounded supremum and bounded variation, extended by zero. Define
\[
 D_{a,J}(n)=\frac1a\sum_{j\bmod a} b_a(j)e(-jn/a),\qquad
 V_J(n)=\sum_a\alpha(a) f(n/a)D_{a,J}(n).
\]
For $g$ on the other side set $V_g(n)=\sum_{c\mid n}\gamma(c)g(n/c)$, allowing all $c$ at $n=0$. Its transform is $\sum_c\gamma(c)\widehat g_{\rm per}(c\lambda)$, with periodic extension from $[-1/2,1/2]$.

\begin{proposition}\label{projection}
Suppose that for a large enough constant $C_0$ the following estimate holds,
\begin{equation}\label{localneed}
 \int_{-I+[-C_0/A,C_0/A]}|\widehat V_g(\lambda)|^2\dd\lambda
 \ll N^{1-\eta}.
\end{equation}
Then $\R[J]\ll N^{1-\eta'}$ for some $\eta'>0$, uniformly in the choices of $J_a$ and the weights with fixed bounds as above.
\end{proposition}
\begin{proof}
Expand the finite weight in characters of $\mathbb Z/a\mathbb Z$ and use the Poisson comb as in \eqref{sample}, without changing $f(n/a)$. This gives
\begin{equation}\label{proj}
 \R[J]=\sum_n W(n/N)V_J(n)V_g(N-n)+O(N^{1-\theta+o(1)}).
\end{equation}
Indeed $|D_{a,J}(n)|\ll(1+\mathrm{dist}(n,a\mathbb Z))^{-1}$ by geometric summation and bounded variation. For a nearest shift $\ell$, $|\ell|\le a/2$, one has $a\mid n-\ell$. If $p\mid (a,c)$ then $p>N^\theta$, $p\mid N-\ell$ and $n\equiv N\bmod p$. For each such $\ell$ there are $O(N^{1-\theta+o(1)})$ possible $n$, and for each $n$ the divisor bound applies to $n-\ell,N-n$. Summing with weights $O(1/(1+|\ell|))$ proves the error estimate.

One has $\sum_n|V_J(n)|^2\ll N^{1+o(1)}$. To see this, for $|n|\le N^{12}$ sum the positive majorants for $D_{a,J}$ over $a$ using divisors of $n-\ell$. The sum is $N^{o(1)}$ except for the exceptional terms $n=\ell$ which are bounded together by $O(A/(1+|n|))$. The latter cost $O(A^2N^{o(1)})$ in squared norm by \eqref{inputs}. Cauchy on the others reduces the estimate to
\[
 N^{o(1)}\sum_{a\asymp A}\sum_{|\ell|\le a/2}
 \frac1{1+|\ell|}\sum_{v\in\mathbb Z}|f(v+\ell/a)|^2\ll N^{1+o(1)}.
\]
The inner sum is $\|f\|_2^2$ by Parseval. For larger $n$ use $|f(n/a)|\ll N^4a/|n|$, by bounded variation of the cut transform in \eqref{inputs}. The tail costs $O(N^8 A^4/N^{12})$.

Sampling the band-limited $f$ gives the exact transform in $L^2(\TT)$,
\begin{equation}\label{transform}
 \widehat V_J(\lambda)=\sum_a\alpha(a)\sum_{j\bmod a} b_a(j)
                 \sum_{v\in\mathbb Z}\widehat f(a\lambda+j-av).
\end{equation}
To obtain \eqref{transform}, take Fourier coefficients term by term on the right. Substitution $t=a\lambda+j-av$ gives exactly $a^{-1}e(-jn/a)f(n/a)$ for each $a,j$. The support thus lies in $-I+[-O(1/A),O(1/A)]$. Multiplication by $W(n/N)$ enlarges the support by at most $N^{-1+\epsilon}$ up to an arbitrarily small $L^2$ error, by Poisson summation and smooth decay. In \eqref{proj} integrate the product of the two transforms against $e(N\lambda)$, then apply Cauchy--Schwarz on the enlarged arc. The global squared norm of $\widehat V_g$ is $O(N^{1+o(1)})$ by the same argument taking the full residue system. This proves the assertion.
\end{proof}

\section{Uniformity in the center of an interval}\label{arcmethod}
We now prove the energy bound needed in Proposition~\ref{projection}.
\begin{proposition}\label{localprop}
Suppose \eqref{conditions} holds, with $0<h<1/3$, and set $H=N^h$. Then
\begin{equation}\label{any}
 \sup_{\sigma\in\TT}\int_{\|\lambda-\sigma\|\le4/H}
              |\widehat V_g(\lambda)|^2\dd\lambda\ll N^{1-\eta}.
\end{equation}
\end{proposition}
\begin{proof}
Choose $0<\omega<\min(\nu,\theta,h)/100$. In the first case of \eqref{conditions} impose also $\omega<(15h-4)/60$, and in the second case take $\omega<(h-u)/100$. We give two estimates for the raw product. Only the first is needed for the full range of sieve cells. Delete from the circle the set
\[
 \mathcal D=\bigcup_{q\le N^\omega}\bigcup_{b\bmod q}^{*}
     \{\lambda:\|\lambda-b/q\|\le Q/(C_1N)\}.
\]
Here $C_1$ is a sufficiently large fixed constant. The transform $\widehat V_g$ vanishes on this set by \eqref{fdef}, since $cD\ll N$. On its complement replace the integer samples of $g$ by $\delta_*$. The squared norm of the difference of transforms is $O(N^{1-\eta'})$. For $0<|n|\le N^{12}$ use \eqref{inputs} and the divisor bound as in \eqref{compare}. At zero the squared cost is $O(C^2N^{o(1)})$, and for $|n|>N^{12}$ use the variation bound as in Proposition~\ref{projection}. It suffices to treat the raw product and the model separately outside $\mathcal D$.

\paragraph{A mean square over characters.}
We first treat $4/15<h<1/3$. Let $E=CD$ and write $b$ for the Dirichlet convolution of the prime indicators in $cd$. Dirichlet approximation with parameter $\lfloor\sqrt H\rfloor$ gives a reduced fraction $a_1/q$ such that
\[
 q\le\sqrt H,\qquad \|\sigma-a_1/q\|\le 2/(q\sqrt H).
\]
In the arc under consideration write $\lambda=a_1/q+z$ modulo one with $|z|\le 6/(q\sqrt H)$. The terms with $(n,q)>1$ in $\widehat b$ have global squared norm $\ll EN^{-\theta+o(1)}$ by Parseval. Indeed a shared prime $p$ exceeds $N^\theta$, and at most $O(E/p)$ products in the support are divisible by $p$, up to bounded multiplicity.

On the units modulo $q$ write $e(-a_1 n/q)=\sum_{\chi\bmod q}u_\chi\chi(n)$. Orthogonality gives
\[
 \sum_\chi |u_\chi|^2=1,\qquad u_{\chi_0}=\mu(q)/\vp(q)
\]
for the principal character $\chi_0$. For $q>N^\omega$ the principal term by itself has global squared norm $\ll EN^{-2\omega+o(1)}$. For the other characters Cauchy--Schwarz costs the sum of their squared norms, with no additional factor $q$. For $q\le N^\omega$ include the principal character in this sum as well.

Write $Y_i$ for the prime scales in $cd$ and $P_\chi(s)=\prod_i \sum_{p\in I_i,\ p\nmid N}\chi(p)p^{-1-is}$. Put
\begin{equation}\label{timeheight}
 S=\frac{N^\omega E}{q\sqrt H},\qquad
 \mathcal J_\chi=\{s:|s|\le S,\ (\chi\ne\chi_0\ \text{or}\ |s|\ge Q^{1/2})\}.
\end{equation}
We claim
\begin{equation}\label{hybrid}
 \sum_{\chi\bmod q}\int_{\mathcal J_\chi}|P_\chi(s)|^2\dd s
                    \ll N^{-\eta_1}
\end{equation}
for some $\eta_1>0$. The uniform explicit formula estimate \cite[(4.7)]{PS}, with exponent two, reads
\begin{equation}\label{zeroweight}
 |P_\chi(s)|^2\ll T^{O_\theta(1)}
 \left(\frac{\one_{\chi=\chi_0}}{(1+|s|)^2}+\frac1E+
 \sum_{|\gamma|\le 2N^8}\frac{E^{-2(1-\beta)}}{1+|s-\gamma|}\right)
\end{equation}
for $|s|\le N^3$. The sum runs over the zeros $\beta+i\gamma$ in the open critical strip for this character, with multiplicity. In particular, it counts the zeros of the primitive inducing character. The bounds are uniform in $q$ here. To see why $E$ occurs in every zero weight, put $w_i=\log Y_i/\log E$ and apply weighted arithmetic--geometric mean to the individual prime sums raised to the powers $2/w_i$. Each $Y_i^{2(\beta-1)/w_i}$ equals $E^{-2(1-\beta)}$.

The first two terms in \eqref{zeroweight} cost $\ll N^{o(1)}(Q^{-1/2}+qS/E)$. A zero of height $\le2S$ has kernel integral $O(T)$ and a zero at height $\asymp Y>2S$ has kernel integral $O(S/Y)$. For $d=1-\beta\ge13/30$ the elementary count $O(qYT)$ up to height $Y$ therefore gives a total
\[
 \ll N^{o(1)}qS E^{-13/15}\ll N^{2/15+\omega-h/2+o(1)}.
\]
For $1/8\le d\le13/30$ use \cite[Theorem 1.2]{cgl}. The zero-free half-plane in \cite{zero} gives the lower endpoint. For each strip of width $1/T$ with lower endpoint $d$, the two counting terms at height $Y$ are, up to subpower losses, $q^{7d/3}Y^{2d}$ and $(qY)^{30d/13}$. Both height exponents are at most one. Thus $S/Y$ absorbs the dyadic growth beyond $2S$. Equivalently one may apply the density estimate on a fixed finer-than-required grid in $d$ and use monotonicity, taking the mesh small in terms of the strict exponent margins. The two integrated bounds, apart from $N^{o(1)}$, are
\begin{align}
 E^{-2d}q^{7d/3}S^{2d}
 &=\left(N^{2\omega}q^{1/3}/H\right)^d
 \le N^{(2\omega-5h/6)d},\notag\\
 E^{-2d}(qS)^{30d/13}
 &\ll N^{(4-15h+30\omega)d/13}.\label{densitygain}
\end{align}
Each exponent is negative with a fixed margin. This proves \eqref{hybrid}.

For clarity, take $\psi$ smooth of compact support in $(0,\infty)$ and equal to one on the scaled support of $b$. With $w=Ez$, Mellin inversion gives
\begin{equation}\label{chartrans}
 \sum_n b(n)\chi(n)e(-nz)=
 \frac E{2\pi}\int_{\mathbb R} E^{is}P_\chi(s)
      \left(\int_0^\infty\psi(y)y^{is}e(-wy)\dd y\right)\dd s .
\end{equation}
The integral for $|s|>S$ is negligible to every power by integration by parts, since $|w|\le 6S N^{-\omega}$. When the principal character is retained, $q\le N^\omega$ and $\lambda\notin\mathcal D$ give $|w|\gg Q/L$. For this character we may omit $|s|<Q^{1/2}$ by the same argument. These errors stay negligible after summing the characters. Extend the squared integral of the truncated expression to all $w$. Plancherel in $w$ and then in $\log y$ bounds the squared norm in $z$ by
\[
                  \ll E\int_{\mathcal J_\chi}|P_\chi(s)|^2\dd s .
\]
Here $\dd z=\dd w/E$, and $y$ stays in a fixed compact subset of $(0,\infty)$. Summation and \eqref{hybrid} prove the required estimate for the raw product.

\paragraph{An alternative when a small prime factor is present.}
Suppose now that the second condition in \eqref{conditions} holds. This argument also covers $h\le4/15$ and uses only Lemma~\ref{prime} for prime cancellation.

\emph{Away from small denominators.}
Dirichlet approximation with parameter $\lfloor HN^{-\omega}\rfloor$ gives a reduced fraction $b/q$ with
\[
 1\le q\le HN^{-\omega},\qquad
 |\sigma-b/q|\le\min\{q^{-2},2N^\omega/(qH)\}
\]
in a lift of the circle. First take $q\ge N^\omega$.
For the raw product, isolate the prime interval $P$ to get
\[
 Z(\lambda)=\sum_{p\asymp P}u_p\sum_{v\asymp Y}v_1(v)e(-pv\lambda),
 \qquad N/L\ll PY\ll N,\qquad |u_p|,|v_1(v)|\ll N^{o(1)} .
\]
The other prime factors are combined into $v_1$. Majorize the arc by a periodized nonnegative Schwartz function $\Psi(H(\lambda-\sigma))$ with $\Psi\ge1$ on $[-4,4]$. Cauchy in $p$ removes $u_p$ and extends the outer square sum to all integers $p\asymp P$. Expand the inner square. With $d$ the difference of two $v$ indices, the Fourier weight is $H^{-1}\widehat\Psi(pd/H)e(-pd\sigma)$. Partial summation in $p$ therefore gives
\begin{equation}\label{bil}
 \frac1N\int_{\|\lambda-\sigma\|\le4/H}|Z(\lambda)|^2\dd\lambda
 \ll N^{o(1)}
 \left\{\frac PH+\frac1H\sum_{d\ge1}(1+Pd/H)^{-3}
                     \min(P,\|\sigma d\|^{-1})\right\}.
\end{equation}
The diagonal is the first term. For each nonzero difference there are $O(Y)$ pairs of indices and the Fourier weight, after extraction of $H^{-1}$, has smooth amplitude of total variation $O((1+P|d|/H)^{-3})$. In consecutive blocks of length $\lfloor q/2\rfloor$ the points $\sigma d$ are separated modulo one by at least $1/(2q)$, by $|\sigma-b/q|\le q^{-2}$. Thus the sum of the minimum over $1\le d\le R$ is $\ll (1+R/q)(P+q\log(2q))$. Summing dyadic ranges starting at $H/P$ bounds \eqref{bil} by
\[
 N^{o(1)}\left(P/H+1/P+1/q+q/H\right),
\]
a power saving. The scale $H/P$ is needed in this argument.

\emph{Near a small denominator.}
Now let $q<N^\omega$. On the required set $\lambda=b/q+z$ we have
\[
     Q/(C_1N)<|z|\le N^{2\omega}/H.
\]
Put $E=PY$ and expand $e(-bpv/q)$ in characters of the units modulo $q$ with absolute coefficient sum at most $q$. All the variables are units. In \eqref{chartrans} factor the Dirichlet polynomial as
\[
 P_\chi^{(1)}(s)=\sum_p u_p\chi(p)p^{-1-is},\qquad
 Y_\chi(s)=\sum_v v_1(v)\chi(v)v^{-1-is}.
\]
Thus the product in \eqref{chartrans} is $P_\chi^{(1)}Y_\chi$, with $u_p$ the designated prime indicator. Here $|w|\gg Q/L$ and $|w|\ll N^{2\omega}N/H$. Truncate to $Q^{1/2}\le |s|\le S=N^{3\omega}N/H$ by the integration by parts argument above.

On the remaining range Lemma~\ref{prime} gives
\[
 |P_\chi^{(1)}(s)|\ll N^{o(1)}(Q^{-1/2}+P^{-1/9}).
\]
The elementary mean value estimate gives
\[
 \int_{-S}^S |Y_\chi(s)|^2\dd s\ll N^{o(1)}(1+S/Y)\ll N^{o(1)}.
\]
For the off-diagonal terms use $|\log(v/v')|^{-1}\ll Y/|v-v'|$. The last inequality uses $S/Y\ll LN^{3\omega}P/H$. Plancherel in $w$, followed by Plancherel in $\log y$ on the support of $\psi$, bounds the squared integral with respect to $z$ by
\[
 \ll E\int_{Q^{1/2}\le|s|\le S}|P_\chi^{(1)}(s)Y_\chi(s)|^2\dd s
       +O(N^{-10}).
\]
The cost $q^2$ of returning from the character expansion is absorbed by our choice of $\omega$. This proves the uniform saving for the raw term.

\paragraph{The model.}
Write the model transform as a sum over $c$ and the Ramanujan denominators $s\in\QQ$. By partial summation, a reduced frequency $l/s$ in the model at $c\lambda$ gives peaks at $\zeta=l/(cs)$ modulo one with bound
\[
 \frac{D N^{o(1)}}{s}\,(1+N\|\lambda-\zeta\|)^{-1}.
\]
For each $c,s$ and each reduced class $l\bmod s$, take just the root $\zeta$ of $c\zeta=l/s$ closest to $\lambda$ on the circle, breaking ties arbitrarily. Indeed $\|c\lambda-l/s\|=c\|\lambda-\zeta\|$ and $cD\gg N/L$. To bound the nearby terms we can enlarge the sum to all lifts, since the kernels are positive. For a reduced center of denominator $v$, the condition $(l,s)=1$ implies $s\mid v$ and $v/s\mid c$. The weighted multiplicity is therefore $\ll N^{o(1)}C/v$, by summing $s^{-1}O(Cs/v)$ over $s\mid v$.
Distinct centers are separated by $\gg(CQ)^{-2}\gg N^{-1}$, so the sum of their kernels $(1+N\|\lambda-\zeta\|)^{-1}$ at a point is $O(T)$. For $v<N^\omega$ each kernel has squared integral $O(1/(NQ))$ outside $\mathcal D$. There are $O(N^{2\omega})$ such fractions. Even the triangle inequality for their $L^2$ norms therefore gives squared cost
$\ll N^{1+4\omega+o(1)}/Q$.

For $v\ge N^\omega$, the centers at distance at most $8/H$ from $\sigma$ and with $v\asymp V$ number $O(1+V^2/H)$ by spacing. The sum of the squared weighted multiplicities of all these nearby centers is
\[
           \ll N^{o(1)} C^2(H^{-1}+N^{-2\omega}).
\]
Cauchy--Schwarz with the kernels, followed by integration, gives a squared contribution $\ll N^{1+o(1)}(H^{-1}+N^{-2\omega})$. For centers farther than $8/H$ from $\sigma$, keep only the chosen nearest root for each $(c,s,l\bmod s)$ at the given $\lambda$. The sum of their weights is at most
\[
 N^{o(1)}\sum_{c\asymp C}\sum_{s\in\QQ}\frac{\vp(s)}s
 \ll N^{o(1)}CQ .
\]
Counting every lift in this last sum would lose a factor of order $C$. Their pointwise contribution on the arc is $O(N^{o(1)}QH)$, and their squared integral is $O(N^{o(1)}Q^2H)$. This proves \eqref{any}.
\end{proof}

Since $H/A=o(1)$ by \eqref{sizes}, Propositions~\ref{projection} and \ref{localprop} prove Theorem~\ref{thm:short} for the full sum. In particular the location of the interval may depend on every parameter of the cell.

\section{Translation symmetry and primitive frequencies}\label{compat}
\subsection{Passing to a sharp interval}
Let $\psi_H$ be a nonnegative smooth probability density obtained by periodizing $H\psi(Ht)$ for a fixed smooth probability density $\psi$ supported in $(-1/4,1/4)$. For an arbitrary arc $I$ put
\[
 U_I=(\one_I-\one_{I+1/2})*\psi_H
\]
with convolution on $\TT$. Translation by $1/2$ negates $U_I$. Its Fourier coefficients vanish at even integers and at $\ell\ne0$ are $\ll_j|\ell|^{-1}(1+|\ell|/H)^{-j}$ for every $j$. Fix $\omega_1>0$ with $h+\omega_1<1/3$. The sum above $|\ell|=HN^{\omega_1}$ is negligible to every power even after inserting the polynomial bound for the full sum from \eqref{R}. Below it Proposition~\ref{oddprop} applies with a fixed margin and the coefficients have absolute sum $O(T)$. Thus $\R(U_I)\ll N^{1-\eta}$. The difference from the unsmoothed weight is a sum of at most four bounded-variation weights, each supported on an interval of length at most $1/H$ about an endpoint. This follows by writing an interval as a difference of two step functions in a lift and periodizing the endpoint errors. Propositions~\ref{projection} and \ref{localprop} remove them. Hence \eqref{summaryone} holds for $\R$.

\subsection{Compatibility with the frequency restrictions}
For a common function $M$ of bounded supremum and bounded variation on $\TT$ we have
\begin{equation}\label{surveq}
                     \R^{\surv}(M)=\R(M)+O(N^{1-\eta}).
\end{equation}
Indeed \eqref{inputs} gives the supremum and norm hypotheses of \cite[Proposition 5.1]{PS}, and the two deleted intervals about zero have radii $Q/B,Q/D$. The short scales obey the hypotheses in either orientation after ordering their sizes, since the maximum is at least a constant times $N^{1/3}/L$. The proposition removes the aggregate with $(k,ac)>1$, which includes zero. For the remaining $1\le |k|\le N^\kappa$ use \cite[Theorem 6.1(i)]{PS} with multiplier $\one_{(k,ac)=1}M(k\bar c/a)$. Neither result requires the old denominator set in the long factors. This proves \eqref{surveq}. Applying it separately to $I$ and $I+1/2$ completes the proofs of Theorems~\ref{thm:trans} and \ref{thm:short}.

We record two stability properties used below. We may discard an arbitrary set of up to $N^{1/156}$ further polynomially bounded modes by \cite[Theorem 6.1(ii)]{PS}. We may also discard up to $N^{1/8}$ modes at $|k|\asymp\max(A,C)$ by \cite[Proposition 2.3]{PS}. Indeed the spectra here lie in the required unit interval, and interchanging the two sides reverses $k$ and carries along the bounded multiplier. The latter estimate permits arbitrary multipliers, including any prior deletions. Both errors are power savings uniform in the chosen arc. The same deletions must be used for all arcs when defining a single additive set function.

\section{The full signed sum and one half of the circle}\label{fullapplication}
With $\mathcal S_j=\mathcal S(\beta,\delta_1)$ as in \eqref{cellform}, use the multiplicative convolution
\[
 (g_A*_\times g_B)(x)=\int_0^\infty g_A(v)g_B(x/v)\,\frac{\dd v}v .
\]
The two product densities give the main term
\[
 \M_j=\Sg\int W(x/N)(g_A*_\times g_B)(x)
                                    (g_C*_\times g_D)(N-x)\dd x .
\]
\begin{lemma}\label{cellcenter}
For every fixed $J_0>0$ and $I_0=[-1/4,1/4)\bmod 1$ we have
\begin{equation}\label{inputcell}
 \mathcal S_j-\M_j=2\real\R_j^{\surv}(I_0)+O_{J_0}(NT^{-J_0})
\end{equation}
uniformly over the cells with fixed cutoffs.
\end{lemma}
\begin{proof}
The set in \eqref{den} contains all positive denominators $\le Q$ and none above $2Q$. It is the same on both sides. Hence \cite[Proposition 10.2]{PS} gives $\mathcal S_j-\M_j=\mathcal S(\beta_*,\delta_*)+O_{J_0}(NT^{-J_0})$. The extra denominators change neither the matched Ramanujan main term, up to this error, nor the admissibility of the moduli, since $2Q\max(A,C)\ll N^{1/2-\xi+\nu}$. Apply \eqref{compare}, \eqref{surveq} and \eqref{half}, using any $4/15<h<1/3$. The half sum is real before any asymmetric deletions, since $k,-k$ pair by conjugation and the odd denominator $a$ excludes both quarter endpoints.
\end{proof}

\subsection{Identification with the signed sieve}
Use the cells, orientations and coefficients $w_j$ of \cite[\S10.1]{PS}. For precision, the construction takes the largest divisors of the two summands up to their square roots, keeps the larger short scale first and freezes the weight
\begin{equation}\label{oldwt}
 -U_{f_0}(n)(G+V)(m)-\tfrac12 H(n)(K+V)(m)
\end{equation}
in the original order of the summands. We define $G,H,K$ in Section~\ref{weights}. The function $f_0$ in \eqref{oldwt} is specific to this representation. Here $U_{f_0}$ is the smooth M\"obius divisor sum of \cite[(9.1)]{PS}, and $V$ is the divisor square multiplied by one minus a normalized count of prime divisors as in \cite[(9.2)--(9.3)]{PS}. The scale bounds of \cite[(1.7)]{PS} imply \eqref{sizes}. We retain all the cells of that partition and use \eqref{den}--\eqref{fdef} in each.

Define the real signed mass on arcs and its normalized half-circle limit by
\begin{align}
 \mathcal F_N^{(0)}(I)&=\sum_j w_j\real\R_j^{\surv}(I),\notag\\
 \LL_{\rm half}&=\limsup_{\theta\downarrow0}\limsup_{\xi\downarrow0}
 \limsup_{\substack{N\to\infty\\2\mid N}}\frac{\mathcal F_N^{(0)}(I_0)}{\XX}.
 \label{halfdef}
\end{align}
In these iterated upper limits $N$ tends to infinity first. Define $\mathcal B_{\rm full}$ by \cite[(1.12)]{PS}. We use the same central count $R_c(N)$, signed sum $E'$ and constants $c_-,d_0$ as there. Explicitly, $E'$ is given in \eqref{original} below, $c_-$ in \eqref{mean}, and $d_0=2(\log 2-K_0-J_H)$ in the notation of \cite[Proposition 8.1]{PS}.
\begin{theorem}\label{halfapplication}
For fixed cutoffs one has
\begin{equation}\label{firsthalf}
 E'=c_-\XX+2\mathcal F_N^{(0)}(I_0)
       +O(\sqrt\theta\,\XX)+O_\theta(\xi\XX)+o_{\theta,\xi}(\XX).
\end{equation}
Consequently $2\LL_{\rm half}=\mathcal B_{\rm full}$ and
\begin{equation}\label{identitybound}
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{2R_c(N)}{\XX}
 \ge d_0-c_--2\LL_{\rm half}.
\end{equation}
\end{theorem}
\begin{proof}
The reduction and recombination of the means in \cite[(9.6), (10.1), (11.3)]{PS} express $E'-c_-\XX$ as $\sum_j w_j(\mathcal S_j-\M_j)$ with the errors in \eqref{firsthalf}. There are $T^{O_\theta(1)}$ cells and $w_j=O_\theta(1)$. Choose $J_0$ more than three above the exponent in this cell count and sum \eqref{inputcell}. This proves \eqref{firsthalf}. It follows that
\[
 2\LL_{\rm half}=\limsup_{\substack{N\to\infty\\2\mid N}}\frac{E'}{\XX}-c_-
                 =\mathcal B_{\rm full}
\]
by \cite[(12.3)]{PS}. Finally the switching identity, the unsigned lower bound and the estimate for the signed density in \cite[(7.5), Proposition 8.1 and \S11.2]{PS} give
\begin{equation}\label{switchinput}
              2R_c(N)\ge (d_0-o(1))\XX-E',\qquad
              d_0>0.344740,\qquad c_-<0.011934 .
\end{equation}
This proves \eqref{identitybound}. Since $d_0-c_->0.332806$, the premise of \eqref{preview} gives
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{R_c(N)}{\XX}
 \ge \frac{0.332806-0.330}{2}=0.001403,
\]
which exceeds $0.0014$ and gives the stated bound for all sufficiently large even $N$. The equality $2\LL_{\rm half}=\mathcal B_{\rm full}$ compares normalized limits. The two series have different centering and frequency cutoffs, so it does not identify individual modes.
\end{proof}

\section{Divisor corrections for the signed sieve}\label{weights}
We now introduce the arithmetic coefficients used in the Goldbach application. Write $Y=|\Ip\cap\mathbb Z|$ and $\av U=Y^{-1}\sum_{n\in\Ip}U(n)$. Put
\[
 C(U,V)=\sum_{n+m=N,\ n,m\in\Ip}U(n)V(m),\qquad
 \cov(U,V)=C(U,V)-\Sg Y\av U\av V.
\]
Let $P$ be the prime indicator, let $M(n)$ count prime factors in $[N^{1/10},N^{1/3})$ with multiplicity, and set $\lambda(n)=(-1)^{\Omega(n)}$. Use
\begin{align*}
 G(n)&=\lambda(n)\one_{\Pl(n)\ge N^{1/10}}(1-M(n)/2),\quad
 K(n)=\lambda(n)\one_{\Pl(n)\ge N^{1/4}},\\
 H(n)&=\one_{n=p_1p_2p_3,\ N^{1/10}\le p_1<N^{1/3}\le p_2\le p_3},
\end{align*}
with prime $p_i$ and $\Pl(1)=\infty$. We use $P$ for an indicator only in the arithmetic discussion. The signed quantity from \cite{PS} is
\begin{align}
 E'&=C(P,G)-\tfrac12 C(H,K)\notag\\
   &=(c_-+o(1))\XX+\cov(P,G)-\tfrac12\cov(H,K).\label{original}
\end{align}
For the Dickman function $\rho$ equal to one on $[0,1]$ with $x\rho'(x)=-\rho(x-1)$ for $x>1$, the calculation in \cite[(11.7)]{PS} gives
\begin{align}
 J&=\int_{1/10}^{1/3}\frac{\log(2-3t)}{t(1-t)}\dd t,\notag\\
 c_-&=-\rho(9)-\tfrac12\int_{1/10}^{1/3}\frac{\rho(9-10t)}{t(1-t)}\dd t
 +\tfrac12 J\rho(3)<0.011934 .\label{mean}
\end{align}
Here $J=J_H$ in \cite[(8.11)]{PS}. The upper bound follows from \cite[\S11.2]{PS} since the first two terms in \eqref{mean} are nonpositive. The asymptotic for the product of the means follows from the same calculation and $Y\sim N$.

\subsection{Two estimates for rough integers}
For $V=P,G,H,K$ we use the weighted progression estimate in \cite[(9.7) and \S9.1]{PS}. For fixed $b<1/2$ and any $D_1,D_2>0$ it gives
\begin{equation}\label{bvraw}
 \sum_{d\le N^b}\tau(d)^{D_1}
 \left|\sum_{\substack{m\in\Ip\\m\equiv N\bmod d}} V(m)
       -\frac{\one_{(d,N)=1}}{\vp(d)}\sum_{m\in\Ip} V(m)\right|
       \ll NT^{-D_2}.
\end{equation}
Here $\tau$ denotes the divisor function. We also use its extension there to bounded piecewise smooth weights on fixed lists of primes above a fixed power of $N$, with finitely many linear cuts in logarithmic coordinates. The only additional application will be to a weight on two primes.

\begin{lemma}[Rough linear forms]\label{rough}
Let $N^{1/4}\le X\le N$, $0<s,t\le1/100$, and let $a$ have no prime factor below $N^{\max(s,t)}$. For positive $j\le X$ with $N-aj>0$, the two restrictions
$\Pl(j)\ge N^s$, $\Pl(N-aj)\ge N^t$ hold for
\[
             \ll\frac{\Sg X}{(1+sT)(1+tT)}
\]
integers. With the first restriction alone the bound is $O(X/(1+sT))$.
\end{lemma}
\begin{proof}
Use a smooth real function $\ell$ with $\ell(0)=1$ and $\ell(x)=0$ for $x\ge1$. Majorize the first restriction by the square of
$\sum_{d\mid j}\mu(d)\ell(\log d/(sT))$, and similarly the second with parameter $t$ using only $(d,N)=1$. Each square equals one on the sifted set. Counting in the expansion by the Chinese remainder theorem gives an error at most $O(N^{2s+2t})$ and a main term bounded by $X$ times the expectation with independent uniform residues at different primes. At primes $p\nmid N$ where both tests occur, the two roots are distinct. Their joint divisibility probabilities are dominated by independent indicators of mean $1/(p-1)$ times $(p-1)^2/(p(p-2))$, with bounded product of costs since $2\mid N$. Elsewhere use the single mean $1/p$ for the test present.

The smooth square bound \cite[(9.18)]{PS}, rescaled from $T$ to $sT$ or $tT$, gives an expectation $\ll\prod_p(1-u_p)$ for each square with the indicated independent means $u_p$. Its constant is uniform under this rescaling. Indeed the two estimates in its Fourier proof use $\sum_{p\le z}(\log p)^2/p\ll(\log z)^2$ up to $z=N^{s/(1+|y|)}$ and Mertens' theorem above $z$, giving a polynomial bound in the Fourier variable $y$ independently of $s$. If $sT$ is bounded the corresponding expectation is bounded directly, and likewise for $t$. Omitting the primes dividing $N$ on the second side costs $\ll\Sg$ by \eqref{scale}. Mertens' theorem now proves the bounds, since the rounding error is smaller than the asserted order.
\end{proof}

\subsection{A common divisor correction}
Fix $0<\epsilon<1/50$, $b=1/2-\epsilon$. For each $\epsilon$ fix a smooth function $0\le f_0\le1$, independent of $N$, equal to one up to $1/2-2\epsilon$ on the positive axis and zero from $b$ onward. Put $t_r=\log r/T$. For $U=P,G,H,K$ set
\[
 F_P(r)=\one_{r=1},\quad F_G(r)=-G(r),\quad F_K(r)=-K(r),\quad
 F_H(r)=\one_{r=p_1p_2,\ N^{1/10}\le p_1<N^{1/3}\le p_2}.
\]
At $r=1$ the four respective values for $P,G,H,K$ are $1,-1,0,-1$. These rules attach a prime larger than $\sqrt N$ to the cofactor $r\le N^b$. Define
\begin{equation}\label{newD}
 D_U(n)=\sum_{d\mid n}(\mu*F_U)(d)f_0(t_d)
       =\sum_{r\mid n}F_U(r)\sum_{s\mid n/r}\mu(s)f_0(t_r+t_s),
 \qquad R_U=U-D_U.
\end{equation}
The symbol $*$ denotes Dirichlet convolution. The $r$ with nonzero weight are $1$ or have all prime factors at least $N^{1/10}$. Hence $\sum_{r\le N^b}|F_U(r)|/r\ll1$ by Mertens, and any $n<N$ has only $O(1)$ such divisors.

\begin{theorem}[Covariance and large prime factors]\label{thm:div}
For every pair $U,V$ in this list,
\begin{equation}\label{invar}
 \cov(U,V)=\cov(R_U,R_V)+o_\epsilon(\XX).
\end{equation}
Moreover $R_U(n)=0$ if $n\in\Ip$ has any prime factor greater than $N^{1/2+2\epsilon}$.
\end{theorem}
\begin{proof}
Write $a_U(d)=(\mu*F_U)(d)f_0(t_d)$ and $d_U=-\sum_r F_U(r)f_0'(t_r)/r$. For $z\ge0$ one has uniformly
\begin{equation}\label{mobius}
 \sum_s\frac{\mu(s)}s f_0(z+t_s)=-f_0'(z)/T+O_\epsilon(T^{-2}).
\end{equation}
Partial summation gives this by integrating $\sum_{s\le e^v}\mu(s)/s$, which has integral one on $[0,\infty)$ by the residue of $\zeta$ at one, and finite absolute first moment by the prime number theorem with classical error term. Counting multiples in $\Ip$ gives $\av{D_U}=d_U/T+O_\epsilon(T^{-2})$.

For $C(D_U,V)$ apply the divisor-weighted Bombieri--Vinogradov estimate in \eqref{bvraw} to $V$. It gives the sum of $V$ times
\begin{equation}\label{mixed}
 \sum_{(d,N)=1}\frac{a_U(d)}{\vp(d)}
 =\Sg\left(\frac{d_U}T+O_\epsilon((1+L)/T^2)\right)
\end{equation}
up to arbitrary logarithmic accuracy in the correlation. To verify \eqref{mixed}, write $d=rs$. Replace $\vp(r)$ by $r$ and separate $r$ from $s$ and $N$. The errors are $O(N^{-1/10+o(1)})$, since each prime in $r$ is large. A shared prime costs a sum of $1/p^2$ or of $1/p$ over $p\mid N$, $p\ge N^{1/10}$. The remaining series in $s$ after extracting $1/\zeta(1+z)$ has local factors
\[
 (1-\one_{p\nmid N}p^{-z}/(p-1))/(1-p^{-1-z}).
\]
Their product at zero is $\Sg$. The absolute coefficient mass is $O(\Sg)$ and the absolute logarithmic moment is $O(\Sg(1+L))$. Use the $O(p^{-2})$ tails at $p\nmid N$ and split $\sum_{p\mid N}(\log p)/p$ at $T$. Applying \eqref{mobius} with the convolution shift gives \eqref{mixed}. Since $\sum_{\Ip}|V|\ll N/T$, the mixed covariance is $o_\epsilon(\XX)$.

For $C(D_U,D_V)$ the Chinese remainder theorem gives $Y$ times
\[
 \sum_{(d,e)\mid N}a_U(d)a_V(e)\frac{(d,e)}{de}
\]
with error $O(N^{2b+o(1)})$. Write $d=rs$, $e=tv$. Here $t$ is the second cofactor. Remove $r,t$ sharing a prime with $N$ and any cross divisibilities $(r,tv)>1$ or $(t,s)>1$ before separating $r,t$. This costs $N^{-1/10+o(1)}$ in the coefficient.

Indeed in the original coefficient cross primes divide $N$. For a prime $p\mid N$ in $r$ the sum over $d,e$ is majorized up to $N^{o(1)}$ by
\[
 \sum_{l\mid N}l\sum_{\substack{d\le N\\ [l,p]\mid d}}\frac1d
                    \sum_{\substack{e\le N\\ l\mid e}}\frac1e\ll N^{o(1)}/p
\]
where brackets denote least common multiple. The case of $t$ is symmetric. In the separated expression the same argument applies to $s,v$ with $(s,v)\mid N$, and a cross prime outside $N$ costs a factor $p^{-2}$ from the independent divisibilities.

What remains in $s,v$ has local factor
\[
 1-p^{-1-z}-p^{-1-w}+\one_{p\mid N}p^{-1-z-w}.
\]
After extracting $1/(\zeta(1+z)\zeta(1+w))$, the remaining product again has value $\Sg$ at zero and the same mass and logarithmic moment bounds. At $p\mid N$ its nonconstant coefficients are nonnegative of total mass $1/(p-1)$, and elsewhere the tails are $O(p^{-2})$. Use \eqref{mobius} twice. The coefficient is $\Sg(d_Ud_V/T^2+O_\epsilon((1+L)/T^3))$. Thus the double covariance vanishes to the required accuracy, proving \eqref{invar} by bilinearity.

If $n=pv$ with $p>N^{1/2+2\epsilon}$, then $v<N^{1/2-2\epsilon}$. Only divisors of $v$ enter $D_U$ and all are in the plateau. M\"obius inversion gives $D_U(n)=F_U(v)=U(n)$, proving the last assertion.
\end{proof}

\subsection{Removing all semiprimes}
Put $B_U=R_U\one_{\Omega=2}$ and $S_U=R_U-B_U$. Primes already have zero weight for large $N$. The smaller prime of a surviving semiprime is in $[N^{1/2-2\epsilon}/L,N^{1/2}]$. The $B_U$ are bounded by an absolute constant, even as $\epsilon\downarrow0$. We claim
\begin{equation}\label{semiprime}
 \cov(R_U,R_V)=\cov(S_U,S_V)+O(\epsilon\XX)+o_\epsilon(\XX).
\end{equation}
First, $\cov(B_U,D_V)=o_\epsilon(\XX)$ by the mixed calculation. Indeed $B_U$ is a bounded two-prime weight with finitely many thresholds and smooth functions of the two log coordinates. The two-prime extension of \eqref{bvraw} therefore applies for each fixed $\epsilon$. The diagonal squares cost $N^{1/2+o(1)}$ in the divisor-weighted discrepancy. For $\cov(B_U,V)$ and $\cov(B_U,B_V)$ fix the smaller prime $p$. Both $q$ and $N-pq$ must avoid all primes below $N^{1/100}$. Lemma~\ref{rough} gives $\ll \Sg N/(pT^2)$ choices. At small primes the two excluded classes coincide precisely for primes dividing $N$.

Summing $1/p$ over the band costs $O(\epsilon)+o(1)$, and the mean of $|B_U|$ is $O(\epsilon/T)+o(1/T)$ by the prime number theorem. Expanding the covariance proves \eqref{semiprime}. The mixed calculation avoids an absolute estimate for a divisor correction with constants growing as $\epsilon$ shrinks.

\section{Small factors and the two short divisors}\label{tails}
\begin{proposition}\label{prop:tail}
For $0<\theta\ll\epsilon$,
\begin{align}
 \sum_{\substack{n+m=N,\ n,m\in\Ip\\\Pl(nm)\le N^\theta}}
 |S_U(n)S_V(m)|&\ll_\epsilon\sqrt\theta\,\XX+o_\epsilon(\XX),\label{tail}\\
 \sum_{\substack{n\in\Ip\\\Pl(n)\le N^\theta}}|S_U(n)|
 &\ll_\epsilon\sqrt\theta\, N/T+o_\epsilon(N/T).\notag
\end{align}
The unrestricted versions hold with $\sqrt\theta$ replaced by one.
\end{proposition}
\begin{proof}
Fix $\sigma=\epsilon/20$ and assume $\theta<\sigma/4$. The letters $u,v$ in this proof are local band parameters. Split each least prime into bands $N^{u/2}<\Pl(n)\le N^u$, $u=\sigma 2^{-j}$, $j\ge0$, plus a top band $\Pl(n)>N^\sigma$ of parameter $\sigma$. Use $v$ on the opposite side. Empty bands can be omitted. We prove that on two such bands
\begin{equation}\label{sqtail}
 \sum |S_U(n)|^2\ll_\epsilon u^2\XX/v .
\end{equation}
For the bounded original and semiprime weights only the top $n$ band matters. Lemma~\ref{rough} with $a=1$, $s=\sigma$ and $t=v/2$ gives the result with a constant depending on $\epsilon$.

For $D_U$ apply Cauchy to the bounded number of nonzero $r$ in \eqref{newD}. Fix $r$ and write $n=rj$, $m=N-rj$. We need to square
\[
 U_r(j)=\sum_{s\mid j}\mu(s)f_0(t_r+t_s).
\]
Majorize the $m$ restriction by $\big(\sum_{d\mid m,\ (d,N)=1}\mu(d)\ell(2t_d/v)\big)^2$ with $\ell$ smooth, supported on $[0,1]$ on the positive axis and $\ell(0)=1$. Use the trivial majorant if $vT$ is bounded. In a lower $n$ band insert $\sum_{p\mid j,\ p\le N^u}1$, since all primes of $r$ are large. Count in $j$ by CRT before estimating the main term. The total rounding error at fixed $r$ is
\[
 \ll N^{2b+3\sigma+o(1)}/r^2
\]
by the two $s$ ranges, two $d$ ranges and the forced prime. This sums with a power saving.

At primes $p\le N^\sigma$ outside $N$, the two excluded residues in $j$ are distinct, as $p\nmid r$. For any nonnegative function of the divisibility indicators, their joint distribution is dominated by independent Bernoulli variables of mean $1/(p-1)$ at cost $(p-1)^2/(p(p-2))$. Indeed the true probabilities are $1/p,1/p,1-2/p,0$. These costs have bounded product because $N$ is even. Use mean $1/p$ for the $j$ indicator alone elsewhere.

In the independent model apply \cite[(9.18)]{PS} to $x\mapsto f_0(t_r+x)$. Its smooth extension can be taken as a translate of a single compactly supported extension of $f_0$, so its Fourier majorant is uniform in $r$. Use all primes up to $N^b$ on the $j$ side. With $X_p$ the corresponding indicators, the unforced second moment is $O_\epsilon(1/T)$ and inserting $X_p$ costs a further factor $O(t_p^2/p)$. Thus the expectation with the sum over forced primes is
\[
           \ll_\epsilon \frac1T\sum_{p\le N^u}\frac{t_p^2}{p}
             \ll_\epsilon \frac{u^2}T .
\]
The unforced estimate suffices in the top band since $u=\sigma$ there.

The same calculation with $\ell$ and scale $vT/2$ bounds the other square by $O(\Sg/(vT))$, since deleting the primes of $N$ costs at most a constant times $\Sg$. Multiplying by $O(N/r)$ and summing $|F_U(r)|/r$ proves \eqref{sqtail}. Interchanging sides gives $v^2\XX/u$. Hence the absolute contribution is $\ll_\epsilon\sqrt{uv}\,\XX$ by Cauchy. Sum the geometric series, using $u\le2\theta$ or $v\le2\theta$ for the tail. For the one-variable estimate the square sum is $O_\epsilon(u^2N/T)$ and the band has $O(N/(uT))$ elements by Lemma~\ref{rough}. This proves \eqref{tail} and its variants.
\end{proof}

\subsection{Short divisors on both sides}
Now fix $\theta$ and use only products with all factors above $N^\theta$. Repeated primes or primes dividing $N$ cost $O_\theta(N^{1-\theta+o(1)})$ in the correlation and negligibly in the means. Coefficients are bounded for fixed $\theta$. By Theorem~\ref{thm:div} and the definition of $S_U$, a nonzero value of $S_U(n)$ requires $\Omega(n)\ge3$ and $p\le N^{1/2+2\epsilon}$ for each $p\mid n$. Impose these two restrictions on each variable, both in the correlation and in the product of the means. Choose $a$ as the largest divisor of $n$ up to $\sqrt n$, and $c$ similarly for $m$. Both scales satisfy
\begin{equation}\label{lower}
                 A,C\gg N^{1/3}/L.
\end{equation}
Indeed a prime above $\sqrt n$ leaves a complement at least $N^{1/2-2\epsilon}/L$ by the upper bound on that prime, and a prime in $[n^{1/3},\sqrt n]$ suffices by itself. Otherwise multiply successive primes until reaching $n^{1/3}$, staying below $n^{2/3}$. The smaller of that product and its complement works.

Discard a chosen divisor in $[N^{1/2-\xi},\sqrt N]$ at cost $O_{\epsilon,\theta}(\xi)\XX+o_{\epsilon,\theta}(\XX)$ for $0<\xi\ll\theta$. For a fixed rough divisor $a$ both the cofactor $b$ and the opposite integer $N-ab$ are rough. Sieving $b,N-ab$ at exponent $\theta/10$ gives $O_\theta(\Sg N/(aT^2))$. The reciprocal mass of the rough $a$ in the band is $O_\theta(\xi)+o_\theta(1)$ by the single-variable bound of Lemma~\ref{rough} and partial summation. Use the analogous single sieve for the means.
\section{The sign when all primes are large}\label{triples}
Fix $1/4\le u<1/3$. We consider only pairs for which every prime on \emph{both} sides is at least $N^u$. Since $\Omega\ge3$ on the support of $S_U$ and $n,m<N$, both sides must be triples. Denote this set of integers by $\mathcal T_u$.

For $u=3/10$ each exponent is below $2/5$, so the following boundary issue is absent. In general the part with a prime exponent in $[1/2-2\epsilon,1/2]$ costs $O(\epsilon)\XX+o_\epsilon(\XX)$. Indeed, fix this prime and one other prime of the triple and upper-sieve the last prime and the opposite side. For product $z$ of the two fixed primes the range has length $O(N/z)$, with $N/z\ge N^{1/4}$. By Lemma~\ref{rough} the bound is $O(\Sg N/(zT^2))$. The reciprocal prime mass of the narrow band is $O(\epsilon)+o(1)$, and all triple weights are absolutely bounded. The same deletion in the means costs $O(\epsilon/T)+o(1/T)$.

On every remaining squarefree triple in $\mathcal T_u$ only the empty divisor and the three single primes enter \eqref{newD}, all with cutoff one. Direct substitution gives
\begin{equation}\label{triplevals}
 S_P(n)=2,\qquad S_G(n)=M(n)-6,\qquad
 S_H(n)=H(n),\qquad S_K(n)=-6 .
\end{equation}
Indeed $D_U(n)=\sum_{p\mid n}F_U(p)-2F_U(1)$ in this case. For $G$ the three single primes contribute $3-M(n)/2$ and $F_G(1)=-1$. All products of two of the primes exceed the support of $f_0$.
Consequently the summand of the corrected signed correlation is
\begin{equation}\label{neg}
 S_P(n)S_G(m)-\tfrac12 S_H(n)S_K(m)
       =-12+2M(m)+3H(n)\le-3 .
\end{equation}
Discarding this nonpositive summand gives an upper bound. The subtraction of the product of means in the covariance must still be accounted for.

Write $r_u/T$ for the asymptotic density of $\mathcal T_u$ in $\Ip$ and $j_u/T$ for the part with $H=1$. Integration in logarithmic prime coordinates gives
\begin{equation}\label{consts}
 r_u=\frac13\int_u^{1-2u}\frac{\log((1-u-t)/u)}{t(1-t)}\dd t,\qquad
 j_u=\int_u^{1/3}\frac{\log(2-3t)}{t(1-t)}\dd t .
\end{equation}
Indeed the ordered triple density on $t+s+v=1$ is $\dd t\,\dd s/(tsv)$, with $1/6$ for all permutations. Integrate $s$ from $u$ to $1-t-u$. For $j_u$ specify the one marked prime first, then integrate the other two from $1/3$ with the symmetry factor $1/2$. The prime number theorem justifies the densities by boxes, since $\log n/T=1+O(\log L/T)$ uniformly. Triples with $M=3$ number at most $\pi(N^{1/3})^3=O(N/T^3)$, and $M=0$ is impossible. The mass of $M$ thus has constant $2r_u-j_u$, giving the following upper cost in units of $\XX$, up to $O(\epsilon)+o_\epsilon(1)$,
\begin{equation}\label{cost}
 \boxed{\quad C_u=12r_u^2-2r_u(2r_u-j_u)-3j_u r_u=8r_u^2-j_u r_u .\quad}
\end{equation}
For $u=3/10$ we use only
\begin{equation}\label{cost30}
                  C_{3/10}<0.004 .
\end{equation}
The elementary comparisons below verify \eqref{cost30}. As $u$ increases to $1/3$, the omitted region shrinks and $C_u$ tends to zero. The range $u<h<1/3$ in the elementary bilinear argument then shrinks. The character estimate still permits every fixed $4/15<h<1/3$.

\paragraph{Verification of the cost.}
Write $P_m(x)=\sum_{i=1}^m(-1)^{i+1}x^i/i$. For $0\le x\le1$, odd truncations majorize $\log(1+x)$ and even ones minorize it. In the following polynomial integrals replace $x^i$ by $b^{i+1}/(i+1)$ at the indicated upper endpoint $b$.
Take $u=3/10$ in \eqref{consts}. In $r_u$ substitute $x=(1-2u-t)/u$ and in $j_u$ use $x=1-3t$. On $[0,1/3]$ the polynomial
\[
 C(x)=\sum_{i=0}^8\left((3/4)^{i+1}x^i+\tfrac12(-x/2)^i\right)+x^9
\]
majorizes $(4/3-x)^{-1}+(2+x)^{-1}$ by the geometric remainder. We obtain
\begin{align*}
 r_{3/10}&\le\tfrac13\int_0^{1/3}P_7(x)C(x)\dd x<0.02267,\\
 j_{3/10}&\ge\int_0^{1/10}P_2(x)(1+x+x^2+1/2-x/4)\dd x>0.0075 .
\end{align*}
Since $0\le j_u\le r_u$, the expression $8r_u^2-j_u r_u$ is increasing in $r_u$ in this range. Therefore $C_{3/10}\le 8(0.02267)^2-0.0075(0.02267)<0.004$, as claimed.

\subsection{Partition into prime intervals}\label{cells}
Before applying \eqref{lower} we impose the two prime-factor restrictions of Section~\ref{tails} on each summand. We may omit cells on which both products in the following weight vanish identically. No subdivision along zero sets of smooth functions is needed. For the remaining pairs freeze the coefficient on each cell $j$ as
\[
 w_j=S_P(n)S_G(m)-\tfrac12 S_H(n)S_K(m).
\]
For definiteness, evaluate this expression at the least admissible prime in each interval of a nonempty cell. For the restricted sum omit the cells with $n,m\in\mathcal T_u$. For the complete sum keep these cells, in the original order. The choice of divisor, the two cutoff restrictions and the coefficient are common to both sums. In using $S_U$ on a cell, the number of prime coordinates determines $\Omega$ and the products of subsets of the coordinates supply the divisors in \eqref{newD}. Sort the primes in each product. Subdivide $[N^\theta,N]$ geometrically from the left with ratio $1+T^{-D_0}$, truncating the final interval and cutting also at all individual prime thresholds. Take $D_0=10$. The selected divisors and all sharp tests are fixed away from finitely many linear boundaries in the logarithms at fixed parameters. If a cell touches such a boundary, fix all other primes on the affected side with product $z$. The uncertain prime lies in an interval of length $O_\theta(NT^{-D_0}/z)$ plus rounding. There are $O_\theta(N^{1-\theta})$ possible choices of other primes and the sum of $1/z$ is bounded by Mertens' theorem. The other integer is determined by $N$. Thus the total boundary cost is $o(\XX)$, as is freezing the smooth factors. Boxes in which two primes on the same side lie in the same interval meet an ordering boundary and are discarded. Choose $W$ symmetric about $1/2$ and equal to one away from strips of width $NT^{-D_0}$ in the $x$ variable at the endpoints of $\Ip$. The strips contain $O(NT^{-D_0}+1)$ integers.

Use the selected divisors as the short factors and group all complementary primes into the long factors. There are $T^{O_\theta(1)}$ cells. By \eqref{lower} and the exclusions near $\sqrt N$, every cell satisfies \eqref{sizes}. In each cell of the restricted sum, at least one product contains a prime below $N^u$. Keep the original order $n=ab,m=cd$ whenever $m$ has such a prime. Otherwise exchange the products, so that the small prime occurs in $cd$. The signed coefficient $w_j$ retains its original order of arguments. All four groups are nonempty. The interval scale is its left endpoint. The second alternative of \eqref{conditions} applies to the restricted sum for $u<h<1/3$, and the first applies to every cell in the complete sum for $4/15<h<1/3$.

The main term for every cell is again $\M_j$ of Section~\ref{fullapplication}. Lemma~\ref{cellcenter} applies in this orientation because Proposition~10.2 of \cite{PS} is symmetric in the two short scales and \eqref{lower} holds on both sides.

\subsection{Recombining the means}
We recombine the $\mathcal M_j$ before identifying them with products of means. At real product $x$ each prime integral has density obtained by putting $p_i=N^{t_i}$ and solving $\sum_i t_i=\log x/T$ for the last coordinate. This gives $T^{-1}\prod_i t_i^{-1}$ times Lebesgue measure in the other coordinates. The last exponent changes by $O(\log L/T)$ uniformly on $\Ip$ when $\log x/T$ is set to one. Boundaries of the remaining tests have measure zero on that simplex, since they involve proper subproducts or differences of distinct divisors after canceling common factors. Tests involving the full product are fixed by the central range. Thus after summation the density on each side is its mean up to $o(1/T)$ by dominated convergence and the prime number theorem. In the restricted sum the constraint excluding two triples subtracts a product of two restricted densities. This proves the required main-term identification.
More precisely, for the complete sum the integral of each recombined product equals $\Sg Y$ times the product of the corresponding restricted arithmetic means, up to $o_{\epsilon,\theta,\xi}(\XX)$. This follows by integrating the two $O_{\epsilon,\theta}(1/T)$ densities and using the preceding uniform approximation together with the prime number theorem on the partition. The endpoints and transition strips have relative measure $o(1)$. In the restricted sum one must subtract the analogous products for the deleted triples exactly once.

\section{The representation without semiprimes}\label{end}
Fix $1/4\le u<1/3$ and $0<\kappa<1/132$. Choose $\epsilon$ first, then $\theta$ sufficiently small in terms of $\epsilon$, then $\xi$ sufficiently small in terms of both. For the two collections of cells in Section~\ref{cells} put
\begin{equation}\label{actualB}
 \mathcal F_N(I;v)=\sum_{j\in\mathcal C_v} w_j\real\R_j^{\surv}(I),
 \qquad \BB_N(v)=\mathcal F_N(I_0;v),\quad v\in\{*,u\}.
\end{equation}
Here $\mathcal C_*$ is the complete collection and $\mathcal C_u$ omits the specified pairs of triples. Set
\begin{equation}\label{lim}
 \LL(v)=\limsup_{\epsilon\downarrow0}\limsup_{\theta\downarrow0}
        \limsup_{\xi\downarrow0}\limsup_{\substack{N\to\infty\\2\mid N}}
                  \frac{\BB_N(v)}{\XX}.
\end{equation}

\begin{theorem}\label{thm:final}
The complete and restricted sums satisfy
\begin{align}
 2\LL(*)&=2\LL_{\rm half}=\mathcal B_{\rm full},\label{equiv}\\
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{2R_c(N)}{\XX}
           &\ge d_0-c_--C_u-2\LL(u).\label{final}
\end{align}
In particular $\LL(3/10)\le0.163$ implies $R_c(N)\ge0.0014\XX$ for all sufficiently large even $N$.
\end{theorem}
\begin{proof}
By \eqref{original}, Theorem~\ref{thm:div} and \eqref{semiprime} the two covariances may be taken with $S_U$ in each argument at cost $O(\epsilon\XX)+o_\epsilon(\XX)$. Apply Proposition~\ref{prop:tail} to the correlations and their means and impose both short divisor restrictions. Write
\[
 \mathcal E=O(\epsilon)+O_\epsilon(\sqrt\theta)
              +O_{\epsilon,\theta}(\xi)+o_{\epsilon,\theta,\xi}(1).
\]
Recombination of the means gives the complete sum of $w_j(\mathcal S_j-\M_j)$. By \eqref{neg}, omitting the indicated pairs of triples gives an upper bound with the additional mean cost \eqref{cost}. Apply Lemma~\ref{cellcenter}, choosing $J_0$ large enough for the cell count as in Theorem~\ref{halfapplication}. Hence
\begin{align}
 E'/\XX &=c_-+2\BB_N(*)/\XX+\mathcal E,\notag\\
 E'/\XX &\le c_-+C_u+2\BB_N(u)/\XX+\mathcal E .\label{stepE}
\end{align}
The errors here may differ within the stated bounds. Take the limits in \eqref{lim} and use \eqref{switchinput}. The first line identifies the same normalized limit as \eqref{firsthalf}, proving \eqref{equiv}. Taking the same upper limits in the second line gives
\[
 \mathcal B_{\rm full}\le C_u+2\LL(u),
\]
which together with \eqref{switchinput} proves \eqref{final}. For $u=3/10$, \eqref{cost30} and $\LL(3/10)\le0.163$ give $C_{3/10}+2\LL(3/10)<0.004+2\cdot0.163=0.330$. Thus
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{R_c(N)}{\XX}
 \ge\frac{0.332806-0.330}{2}=0.001403>0.0014 .
\]
\end{proof}
For each collection separately, \eqref{half} identifies twice its half-circle limit with its own full-circle limit. The complete collection gives the $0.165$ test. The $0.163$ test uses the restricted collection, in which the nonpositive terms \eqref{neg} are omitted and their means cost $C_{3/10}$. This comparison is one-sided. Removing signed terms need not decrease the sum, and neither upper bound is established here.

\section{Positive contributions on paired arcs}\label{distribution}
Let $\mathcal F$ be any one of $\mathcal F_N^{(0)}$, $\mathcal F_N(\,\cdot\,;*)$ and $\mathcal F_N(\,\cdot\,;3/10)$. The respective choices of cutoffs are as in Sections~\ref{fullapplication} and \ref{end}. Fix $4/15<h<1/3$. For the restricted collection one can instead use the second proof of Proposition~\ref{localprop} with $3/10<h<1/3$.

\begin{theorem}[Paired arcs in one cell]\label{cor:spread}
Suppose $R_c(N)=o(\XX)$ on a sequence of even integers. For sufficiently small fixed cutoffs in the indicated order, there are constants $\delta>0$, $B_1>0$ and $C_1>0$ with the following property. For every sufficiently large $N$ in this sequence, at least $\lfloor N^\delta\rfloor$ pairwise disjoint arcs $I_i\subset I_0$ satisfy
\begin{align}
 N^{-h}<|I_i|&\le N^{-\delta},\notag\\
 \min\{\mathcal F(I_i),\mathcal F(I_i+1/2)\}
          &\ge \frac{\XX}{100N^\delta}.\label{paired}
\end{align}
For each such $N$ there is also a single cell $j=j(N)$ and a possibly different family of at least $\lfloor N^\delta\rfloor$ such arcs with the same length and disjointness conditions. For each arc $I$ in this second family, both $J=I$ and $J=I+1/2$ satisfy
\begin{equation}\label{onecell}
 w_j\real\R_j^{\surv}(J)\ge\frac{\XX}{100T^{B_1}N^\delta}.
\end{equation}
Writing $A_j^+=\max(A_j,C_j)$, more than $N^{1/156}$ distinct nonzero integers $N^\kappa<|k|\le C_1 A_j^+$ on each such $J$ satisfy
\begin{equation}\label{arcfrequencies}
 w_j\real\K_{\one_{(k,ac)=1}\one_J(t_{a,c,k}),j}(k)
     \ge\frac{\XX}{A_j^+ T^{B_1+1}N^\delta}.
\end{equation}
These assertions persist after deleting up to $N^{1/8}$ modes at $|k|\asymp A_j^+$ per cell, provided that the deleted set for each cell is fixed across all arcs. In \eqref{arcfrequencies} only retained modes are counted.
\end{theorem}
\begin{proof}
The lower bound \eqref{switchinput}, the hypothesis $R_c(N)=o(\XX)$ and either \eqref{firsthalf} or \eqref{stepE} give $\mathcal F(I_0)\ge0.16\XX$ when the cutoffs are sufficiently small. Even for the restricted sum the available constant before halving satisfies $d_0-c_--C_{3/10}>0.332806-0.004=0.328806$. The deletions cost a power saving by Section~\ref{compat}, so we retain $0.15\XX$. Fix $B_1$ large enough that there are at most $T^{B_1}$ cells and $C_1$ large enough that $2(a+c)\le C_1 A_j^+$ throughout every cell. Both choices depend only on the fixed cutoffs and scale bounds. Some single cell then has $w_j\real\R_j^{\surv}(I_0)\ge0.15\XX/T^{B_1}$.

For the aggregate take $Y_0=\XX$, and for this cell take $Y_0=\XX/T^{B_1}$. In either case the signed mass under consideration is finitely additive on half-open intervals. Each arc of length at most $N^{-h}$ has mass $O(N^{1-\eta})$ in absolute value, and the masses on any arc and its translate differ by $O(N^{1-\eta})$, by Theorems~\ref{thm:trans} and \ref{thm:short}. We decrease $\eta$ as necessary to allow for the cell count, the permitted deletions and the sparse estimate of \cite[Theorem 6.1(ii)]{PS}. All estimates are uniform in the arc.

Choose $0<\delta<\min(\eta,h)/3$. Split $I_0$ into consecutive half-open intervals of length at most $N^{-h}/2$. Starting from the left, take the shortest consecutive block of pieces with mass at least $b=Y_0/(50N^\delta)$, then repeat from the next piece. Stop when no such block exists. The last piece adds at most $O(N^{1-\eta})=o(b)$, so each completed block has mass between $b$ and $b+o(b)$, even when intermediate sums are negative. The unused remainder has mass less than $b$. At least $4N^\delta$ blocks must therefore be completed. Each has length greater than $N^{-h}$, and at most $N^\delta/2$ have length greater than $N^{-\delta}$. On translating, the mass is at least $b/2$. This proves \eqref{paired} and \eqref{onecell}.

Finally take one of the arcs in \eqref{onecell}. The tail beyond $C_1 A_j^+$ is negligible by Fourier support and smooth decay. The sum of the terms below the threshold in \eqref{arcfrequencies} is bounded above by $O(\XX/(T^{B_1+1}N^\delta))$. If at most $N^{1/156}$ terms reached the threshold, their contribution would be $O(N^{1-\eta})$ by \cite[Theorem 6.1(ii)]{PS}, using $\one_J$ as the common weight and selecting just the retained indices. Both estimates are $o(b)$, contradicting \eqref{onecell}.
\end{proof}

\section{An obstruction and further questions}\label{example}
\subsection{A character example}
A general norm estimate for the dense band would have to exclude the following example. We change both the short and the long coefficients. In particular the example makes no assertion about the centered prime products of Section~\ref{notation}.

Take $N=2p_0$ with $p_0$ a large odd prime, $A=N^{2/5}$ and $B=N/A$. Use primes $a\in[A,1.1A]$, $c\in[1.3A,1.5A]$ and integers $b,d\in[0.2B,0.65B]$. Take a smooth nonnegative $W$ supported on $(0.45,0.55)$, equal to one on $[0.48,0.52]$. For each Dirichlet character $\chi$ modulo this same $N$ set
\[
 \alpha(a)=\chi(a),\qquad \gamma(c)=\overline{\chi(-c)},\qquad
 f(y)=\sum_b\chi(b)\operatorname{sinc}(y-b),\quad
 g(y)=\sum_d\overline{\chi(d)}\operatorname{sinc}(y-d)
\]
with $\operatorname{sinc}(z)=\sin(\pi z)/(\pi z)$ and value one at zero. The spectra lie in $[-1/2,1/2]$, the squared norms are $\ll B$ and the suprema of functions and first derivatives are $O(\log N)$ by summing the translated kernels. Consider the dense range
\[
 0.01A\le |k|\le0.65A,\qquad \|k\bar c/a\|<1/4 .
\]
Every such $k$ is primitive. One may delete any fixed finite set of rational neighborhoods of radii $o(1)$ in the residue coordinate.

Average over $\chi$ only, holding $N$ fixed. By character orthogonality the surviving terms have $ab,cd$ units and $ab\equiv-cd\bmod N$. Both lie strictly between zero and $N$, so $ab+cd=N$. Put $n=ab$. The phase at $x=n$ equals one after exponentiation. For each solution and each retained $k$, the integrated term with the Poisson normalization is
\begin{equation}\label{sinc}
 \frac{W(n/N)}{ac}\,
 \left|[-c/2,c/2]\cap[k-a/2,k+a/2]\right|
 +O(\log N/N).
\end{equation}
Indeed replace $W(x/N)$ by $W(n/N)$ using the bound
$\min(1,|x-n|/N)\min(1,A^2/|x-n|^2)$ on the error integrand up to a constant. The remaining Fourier transform of the product of the two sinc functions gives the intersection length. It is $\gg A$ throughout the stated range. There are $\gg A$ retained $k$ per $a,c$ because $|k|\le a/2$ covers a full residue system and the lower cutoff removes at most $0.02A+2$ integers.

For every $a,c$ there are $\gg N/(ac)$ solutions with $n/N\in[0.48,0.52]$. Use the progression $n\equiv0\bmod a$, $n\equiv N\bmod c$ and require odd $n$. The cofactor ranges then hold. If $n=p_0$ it would be divisible by $a<p_0$, which is impossible. Thus the required odd $n$ and $N-n$ are both units modulo $N$. All other solutions contribute a nonnegative main term in \eqref{sinc}, and there are $O(N/(ac))$ solutions per $a,c$. Hence the character mean of the real part is $\gg N/(\log N)^2\asymp\XX$. At least one character attains that size. The character may depend on the chosen deletions. Even deleting fixed, character-independent spectral intervals of total length $o(1)$ from either sinc transform preserves this lower bound. In the character mean each solution then loses $o(1/A)$ per $k$, since integration over the other Fourier variable in the kernel
$N|\widehat W(N(\lambda/a-\mu/c-k/(ac)))|/(ac)$ costs $O(1/A)$. A bounded number of such deletions also preserves the stated supremum bounds by interval inversion. A general $o(\XX)$ bound for this band and half based only on these norm and support hypotheses is false.

\subsection{Short arcs with a stronger zero estimate}
The restriction $h>4/15$ in the first proof of Proposition~\ref{localprop}
comes from the second exponent in \eqref{densitygain}. We now give the
extension obtained by replacing the density argument with the zero
statement below.

\begin{proposition}[Short arcs using Dirichlet GRH]\label{prop:dirichlet-short}
Assume that every zero of a Dirichlet $L$-function in the open critical
strip has real part $1/2$, for all moduli and all characters.
Under \eqref{sizes}, for every fixed $0<h<1/3$, estimate \eqref{any}
holds uniformly in the center without any additional restriction on the
individual prime scales. Consequently \eqref{summarytwo} holds throughout
this range for both $\R$ and $\R^{\surv}$.
\end{proposition}
\begin{proof}
Alp\"oge announced the result on Dirichlet $L$-functions in \cite{alpoge}.
The precise zero statement used here is recorded for all characters in
\cite[item~4 under \emph{What was verified}]{sutherland}. The principal
pole is treated separately in \eqref{zeroweight}.

Keep $H=N^h$, $E=CD$, $Q=N^\nu$ and choose
$0<\omega<\min(\nu,\theta,h)/100$. Use the first argument of
Proposition~\ref{localprop} with $q\le\sqrt H$ and $S=N^\omega E/(q\sqrt H)$
as in \eqref{timeheight}. For $|s|\le S\le N^3$, the local zero count in
unit intervals gives, uniformly in the character,
\[
 \sum_{|\gamma|\le 2N^8}(1+|s-\gamma|)^{-1}\ll T^2 .
\]
Indeed each unit interval in this range contains $O(T)$ zeros, and summing
the reciprocal weights costs another $O(T)$. Every factor
$E^{-2(1-\beta)}$ in \eqref{zeroweight} is now $E^{-1}$. Hence
\[
 |P_\chi(s)|^2\ll N^{o(1)}
 \left(\frac{\one_{\chi=\chi_0}}{(1+|s|)^2}+\frac1E\right).
\]
The principal term is integrated only for $|s|\ge Q^{1/2}$.
There are at most $q$ characters. Thus
\[
 \sum_{\chi\bmod q}\int_{\mathcal J_\chi}|P_\chi(s)|^2\dd s
 \ll N^{o(1)}(Q^{-1/2}+qS/E)
 =N^{o(1)}(N^{-\nu/2}+N^{\omega-h/2}).
\]
Both exponents are negative, proving \eqref{hybrid} directly.

The Mellin inversion and Plancherel argument following \eqref{chartrans}
therefore saves a power. The terms not coprime to $q$ and the principal
character for $q>N^\omega$ cost $O(E N^{o(1)}(N^{-\theta}+N^{-2\omega}))$
in squared norm. For the model, the nearest-root estimates in Proposition~\ref{localprop}
give, after division by $N$, at most
\[
 N^{o(1)}\bigl(N^{4\omega-\nu}+N^{-h}+N^{-2\omega}+N^{2\nu+h-1}\bigr).
\]
Each term saves a power since $4\omega<\nu$ and $2\nu+h<1$. The sample replacement using \eqref{inputs}
is independent of $h$. This proves \eqref{any}. Since $H/A=o(1)$,
Proposition~\ref{projection} and \eqref{surveq} give the asserted short-arc
estimates.
\end{proof}

The proof allows the saving to depend on $h$. It gives no estimate at
$h=0$ and leaves the total signed mass undetermined. A further question
is whether the same range follows using only the $7/8$ half-plane and
the zero-density estimate used in Section~\ref{arcmethod}.

\subsection{Counting paired arcs}
\begin{problem}
Fix one of the three collections in Section~\ref{distribution}, $4/15<h<1/3$ and $0<\kappa<1/132$. Fix sufficiently small cutoffs in the order of Theorem~\ref{cor:spread}, namely $\theta,\xi$ for the first collection and $\epsilon,\theta,\xi$ for the other two. Take $B_1,C_1$ and a common saving $\eta>0$ as in its proof, then fix $0<\delta<\min(\eta,h)/3$. For each even $N$ and cell $j$, let $D_j(N)$ be the maximum number of pairwise disjoint half-open arcs $I\subset I_0$ with $N^{-h}<|I|\le N^{-\delta}$ for which \eqref{onecell} and \eqref{arcfrequencies} hold on both $J=I$ and $J=I+1/2$, with more than $N^{1/156}$ distinct modes as in the theorem. Determine whether
\[
                         \max_j D_j(N)=o(N^\delta)
\]
as $N$ tends to infinity through the even integers, with all these choices fixed. Take the maximum to be zero for an empty collection.
\end{problem}
The maximizing cell may depend on $N$. Such a bound for even one admissible choice would exclude a sequence with $R_c(N)=o(\XX)$ by Theorem~\ref{cor:spread} without any additional deletions. A separate estimate on each of $O(N^h)$ short arcs need not save a power after summation. The character example shows why additional information on the arithmetic coefficients is relevant.

\end{document}